\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=16.05cm,textheight=25.0cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Nonrigidity of the Kohn spectrum on five-dimensional noncyclic CR space forms},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={CR space forms, Kohn Laplacian, metacyclic groups, free unitary actions}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Kohn nonrigidity of noncyclic CR space forms]{Nonrigidity of the Kohn spectrum on five-dimensional noncyclic CR space forms}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\begin{document}
\begin{abstract}
We give two five-dimensional elliptic CR manifolds with noncyclic fundamental group of order $63$ that are isospectral for the Kohn Laplacian on functions but not CR equivalent, and prove that $63$ is the smallest possible group order for a free noncyclic unitary action in this dimension. For every fixed noncyclic group admitting such an action, there are exactly two CR equivalence classes, which are Riemannian isometric and agree in all bihomogeneous harmonic multiplicities. More generally, in odd complex dimension every noncyclic free unitary action and its complex-conjugate action have these spectral and Riemannian equivalences but are not CR equivalent.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Inverse spectral questions for spherical space forms probe which aspects of the quotient geometry are determined by an operator's eigenvalues and their multiplicities. In the CR setting the Kohn Laplacian plays this role, and its action on the sphere is organized by bihomogeneous harmonic polynomials. For lens spaces, Fan, Kim, Plzak, Shors, Sottile and Zeytuncu \cite{FKPSSZ} proved a Weyl-type law and rigidity for three-dimensional quotients with fundamental groups of the same prime order. A finite subgroup of $U(n)$ acting freely on $S^{2n-1}\subset\C^n$ produces an elliptic CR manifold with the canonical CR structure descended from the sphere; allowing noncyclic groups introduces a more general representation-theoretic setting. Gutierrez, Lauret and Rossetti \cite{GLR} study the function Kohn spectrum on these quotients and construct non-equivalent isospectral CR manifolds, including examples with noncyclic fundamental groups. Question 7.8 in their arXiv version \cite{GLR} asks whether CR-isospectral five-dimensional elliptic CR manifolds with noncyclic fundamental groups must be CR equivalent. They recall the Riemannian rigidity in this dimension due to Ikeda: two Riemannian-isospectral five-dimensional spherical space forms with noncyclic fundamental group are isometric. This does not by itself imply equivalence of their inherited CR structures. Their Section 7 also uses the classical fixed-point-free Type I metacyclic representations and known almost-conjugacy results of Ikeda and Wolf. We use that group framework, with the required precise arithmetic and automorphism checks for composite parameters, to distinguish the CR conjugacy classes even when the underlying Riemannian metrics agree.

Throughout, a free finite unitary action means that no nonidentity group element has eigenvalue one. By \cite[Theorems 2.1--2.2]{GLR}, two such sphere quotients are Riemannian isometric precisely when their groups are conjugate in $O(2n)$, while they are CR equivalent precisely when the groups are conjugate in $U(n)$.

The conjugation of a unitary action by complex conjugation illustrates the distinction between real orthogonal and complex unitary equivalence. We prove that this distinction persists for every noncyclic free unitary action in odd complex dimension, while preserving the entire array of bihomogeneous invariant dimensions. In complex dimension three we further determine the least group order and the number of classes for each fixed admissible abstract group; the prime-dimensional result provides the corresponding broader class count.

\begin{theorem}\label{five}
Let $G$ be a finite noncyclic abstract group admitting a faithful free unitary representation of complex dimension three. Among quotients of $S^5$ by images of faithful free three-dimensional unitary representations of $G$, there are exactly two CR equivalence classes. They are Riemannian isometric, are represented by complex-conjugate groups, and have identical invariant dimensions in every bihomogeneous harmonic space (and hence the same function Kohn spectrum). The least possible order of such a noncyclic group is $63$, and it is realized by an explicit pair.
\end{theorem}

\begin{theorem}\label{odd}
For every odd $n$, every finite noncyclic free subgroup $\Gamma\subset U(n)$ is not unitarily conjugate to its complex-conjugate subgroup $\bar\Gamma$. The corresponding quotients of $S^{2n-1}$ are Riemannian isometric and agree in all invariant bihomogeneous harmonic dimensions.
\end{theorem}

\begin{theorem}\label{prime}
If $n$ is an odd prime, then for every fixed noncyclic abstract group admitting a free unitary action on $S^{2n-1}$ there are exactly $n-1$ unitary conjugacy classes of images of free representations of complex dimension $n$, and $(n-1)/2$ real orthogonal conjugacy classes. All the unitary classes are pairwise matched elementwise in $U(n)$ by bijections of their groups and have identical invariant bihomogeneous harmonic dimensions.
\end{theorem}

The class counts in Theorems~\ref{five} and~\ref{prime} concern a fixed abstract group.

Section~\ref{sec:pair} establishes spectral and Riemannian equivalence of conjugate groups and constructs the pair of order $63$. Section~\ref{sec:group} identifies the coprime metacyclic presentations relevant to odd dimensions, while Sections~\ref{sec:blocks} and~\ref{sec:conj} classify their free blocks and compare conjugacy and eigenvalue matching. Sections~\ref{sec:center} and~\ref{sec:prime} prove the odd-dimensional obstruction, prime-dimensional class counts, and minimality.

\section{Conjugate groups and an explicit pair}\label{sec:pair}
\begin{lemma}\label{lem:conjugate}
For any finite free subgroup $\Gamma\subset U(n)$, its quotient and the quotient by $\bar\Gamma$ are Riemannian isometric and have the same invariant dimensions in every bihomogeneous harmonic representation, hence the same function Kohn spectrum.
\end{lemma}
\begin{proof}
For any finite subgroup $\Gamma\subset U(n)$, the map
\[
 g\longmapsto\bar g^{-1}
\]
is a bijection from $\Gamma$ to $\bar\Gamma$. It preserves the unordered eigenvalue multiset: each eigenvalue $\lambda$ of a unitary $g$ is on the unit circle, so that $\bar\lambda^{-1}=\lambda$. Hence, $g$ and $\bar g^{-1}$ are conjugate in $U(n)$ by the spectral theorem. It follows that in every finite-dimensional unitary-group representation their characters have the same values under this bijection. Averaging a character over a subgroup gives the dimension of its invariant subspace, since the average of the representation operators is a projection onto those invariants. Accordingly, all such invariant dimensions agree for $\Gamma$ and $\bar\Gamma$. In particular, for the bihomogeneous harmonic representations $\mathcal H_{p,q}$ in \cite[Section 2]{GLR} they agree for every $p,q\ge0$; since the Kohn eigenvalues on the sphere are $2q(p+n-1)$, with quotient multiplicities obtained from those invariant dimensions and summed at common eigenvalues, the two quotients are function Kohn-isospectral. Complex conjugation on the ambient $\C^n$ is orthogonal as a real map, preserves the sphere, and conjugates $\Gamma$ onto $\bar\Gamma$. It therefore descends to a Riemannian isometry of the two quotients.
\end{proof}

\begin{proposition}\label{prop:explicit}
There are free noncyclic subgroups of $U(3)$ of order $63$ whose quotients are Riemannian isometric and Kohn-isospectral but CR inequivalent.
\end{proposition}
\begin{proof}
Write $\zeta=e^{2\pi i/7}$, $\omega=e^{2\pi i/3}$, and put
\[
 A=\operatorname{diag}(\zeta,\zeta^2,\zeta^4),\qquad
 B_\pm=\begin{pmatrix}0&1&0\\0&0&1\\\omega^{\pm1}&0&0\end{pmatrix},
 \qquad \Gamma_\pm=\langle A,B_\pm\rangle.
\]
We verify directly their group structure and freeness. The matrices satisfy $A^7=I$, $B_\pm^3=\omega^{\pm1}I$, $B_\pm^9=I$, and $B_\pm A B_\pm^{-1}=A^2$ by cyclic permutation of the diagonal entries. Thus they are images of $C_7\rtimes C_9$, with order-three action by multiplication by two on $C_7$. Every product reduces to $A^xB_\pm^y$ for $0\le x<7$, $0\le y<9$. Such a product is the identity only if $3\mid y$ because otherwise it is a nontrivial cyclic permutation times a nonsingular diagonal matrix. When $3\mid y$ the product is the diagonal matrix $\omega^{\pm y/3}A^x$, which is the identity only when $7\mid x$ and $9\mid y$ by coprimality. Thus each group has order $63$ and is nonabelian by the relation.

For $3\mid y$, the eigenvalues of $A^xB_\pm^y$ are $\zeta^{x r_i}\omega^{\pm y/3}$ for $r_i=1,2,4$, none equal to one unless the element is the identity by coprimality of orders. When $3\nmid y$, the matrix is a single weighted three-cycle. Its cube is the scalar $\zeta^{x(1+2+4)}\omega^{\pm y}I=\omega^{\pm y}I$, different from the identity. Hence, it has no eigenvalue one. This proves freeness.

The two groups are conjugate by complex conjugation, since $\bar A=A^{-1}$ and $\bar B_+=B_-$. The preceding argument gives their spectral equality and Riemannian isometry. They are not unitarily conjugate. Indeed, any isomorphism between the abstract presentations must send the characteristic commutator subgroup $\langle A\rangle$ to itself: the relation gives $[B,A]=A$, and the quotient by $\langle A\rangle$ is cyclic. It therefore sends $A$ to $A^a$ with $7\nmid a$ and $B$ to $A^vB^w$ with $w$ a unit modulo nine. The relation on conjugation by $B$ forces $2^w\equiv2\pmod7$, hence $w\equiv1\pmod3$. Cubing the image of $B$ eliminates the $A^v$ factor by the geometric sum $1+2^w+2^{2w}=0\pmod7$, leaving $B^{3w}=B^3$. Under a hypothetical unitary conjugacy from $\Gamma_+$ to $\Gamma_-$ this would take $B_+^3=\omega I$ to $B_-^3=\bar\omega I$, impossible because unitary conjugation fixes scalar matrices. The quotients are consequently not CR equivalent. In particular, this answers Question 7.8 of \cite{GLR} in the negative.
\end{proof}

\section{The group-theoretic restriction in odd complex dimension}\label{sec:group}
\begin{proposition}\label{prop:typeI}
A finite noncyclic group admitting a free unitary representation of odd complex dimension is a semidirect product of cyclic groups of coprime orders $m,b$, with presentation \eqref{semigroup} below. The normal factor is the commutator subgroup, and $(m,r-1)=1$.
\end{proposition}
\begin{proof}
Let a finite abstract group $G$ act freely by a unitary representation of odd complex dimension $n$. The representation is faithful, since any element in its kernel fixes every vector. Every abelian subgroup is cyclic: its unitary representation diagonalizes simultaneously, and each of its coordinate characters must be faithful, since a nonidentity element in a character kernel would fix that eigenline. A finite subgroup of the unit circle is cyclic, giving the assertion.

All odd-prime Sylow subgroups of $G$ are consequently cyclic by \cite[Lemma 2.3]{Allcock}, which states that a finite group with all abelian subgroups cyclic has cyclic odd Sylow subgroups and cyclic or generalized quaternion Sylow 2-subgroups. In our odd-dimensional unitary setting the Sylow 2-subgroups are also cyclic. For any nonidentity involution its matrix eigenvalues are all $-1$ by freeness, and its determinant is $(-1)^n=-1$. The determinant restricted to a Sylow 2-subgroup has trivial kernel, because a nontrivial finite 2-group kernel would contain an involution. Hence, that Sylow subgroup injects into the unit circle and is cyclic.

We use the following consequence of the proof of \cite[Lemma 2.8]{Allcock}: for a finite group all of whose Sylow subgroups are cyclic, the commutator subgroup $G'$ is cyclic and has order coprime to $|G/G'|$. The lemma's displayed normal cyclic Hall subgroup may also contain central Sylow subgroups; it is the cyclicity and coprimality statement about $G'$ in its proof that is needed here. The quotient $G/G'$ is abelian with cyclic Sylow subgroups, hence itself cyclic. Schur--Zassenhaus gives a cyclic complement to the normal Hall subgroup $G'$. Consequently, in the noncyclic case,
\begin{equation}\label{semigroup}
 G=\langle A\rangle\rtimes\langle B\rangle
   =\langle A,B:A^m=B^b=1,\ BAB^{-1}=A^r\rangle,
 \qquad (m,b)=1,
\end{equation}
where $\langle A\rangle=G'$, $U_j=(\Z/j\Z)^\times$ for $j\ge2$, and $r\in U_m$. We use $U_1=\{0\}$. Since the quotient by $\langle A\rangle$ is abelian and all commutators are generated normally by $[B,A]=A^{r-1}$, the commutator subgroup of this presentation is $\langle A^{r-1}\rangle$ (the quotient by that subgroup is abelian, and the generator is itself a commutator). Our choice $\langle A\rangle=G'$ thus forces $(m,r-1)=1$. Set
\[
 d=\operatorname{ord}_m(r),\qquad s=b/d,\qquad h=(d,s).
\]
The relation $B^b=1$ implies $d\mid b$; noncyclicity implies $d>1$. Write $Z=B^d$, which is central and has order $s$.
\end{proof}
These classical Type~I parameters determine the blocks and conjugacy tests in Sections~\ref{sec:blocks} and~\ref{sec:conj}.

\section{Free blocks for the coprime metacyclic presentation}\label{sec:blocks}
In this section assume \eqref{semigroup} and $(m,r-1)=1$, with $d>1$ as above, allowing composite $m,b,d,s$. Put $\zeta_j=e^{2\pi i/j}$ for $j\ge1$, including $\zeta_1=1$.
\begin{proposition}\label{prop:blocks}
A positive-dimensional free unitary representation exists precisely when every prime factor of $d$ divides $s$. Under this condition its irreducible blocks are the $d$-dimensional representations in \eqref{blocks}, with labels $(k\langle r\rangle,l)$ in $(U_m/\langle r\rangle)\times U_s$, unique up to unitary equivalence. Every free representation is an orthogonal direct sum of such blocks.
\end{proposition}
\begin{proof}
Since $A$ commutes with $Z=B^d$, take any unit vector simultaneously diagonalizing them in a free unitary representation. Their eigenvalues at this vector have exact orders $m,s$ respectively: otherwise a nonidentity power of the corresponding group element fixes the vector. Write the eigenvalues as $\zeta_m^k$ and $\zeta_s^l$ with $k\in U_m$ and $l\in U_s$ (using $U_1=\{0\}$ when $s=1$; the necessity of \eqref{arith} below will exclude this case). Successively apply $B^{-1}$ to this vector. Using $AB^{-1}=B^{-1}A^r$ and centrality of $Z$, the first $d$ vectors $e_i=B^{-i}e_0$ have distinct $A$-eigenvalues $\zeta_m^{kr^i}$, $0\le i<d$. They are orthonormal because eigenspaces for distinct eigenvalues of a unitary matrix are orthogonal. They span an invariant block:
\begin{equation}\label{blocks}
 \begin{split}
 \rho_{k,l}(A)e_i&=\zeta_m^{kr^i}e_i, \qquad 0\le i<d,\\
 \rho_{k,l}(B)e_i&=e_{i-1}\quad(1\le i<d),\\
 \rho_{k,l}(B)e_0&=\zeta_s^l e_{d-1}.
 \end{split}
\end{equation}
The last equality holds since $B^de_0=\zeta_s^le_0$. The orthogonal complement is invariant under the represented group, and repeating gives every free representation as a direct sum of these blocks. Each block is irreducible: a subspace invariant under $A$ is spanned by some of these distinct eigenlines (use the spectral projections, polynomials in $A$); invariance under $B$, which cycles all of them, forces all or none. Two blocks are equivalent as representations precisely when their $A$-eigenvalue sets coincide and their scalar eigenvalue for $Z$ is equal, which is the condition $(k\langle r\rangle,l)$ on labels. Necessity follows from spectra of $A,Z$ and sufficiency by choosing the corresponding starting eigenline and the basis $B^{-i}$; the wrap phase then agrees.

Conversely, formulas \eqref{blocks} define unitary representations of \eqref{semigroup} for $k\in U_m$ and $l\in U_s$: the displayed matrices satisfy $A^m=B^b=I$ and $BAB^{-1}=A^r$. We now establish the arithmetic criterion for freeness. The eigenvalues of $B$ in the block are the $d$-th roots of $\zeta_s^l$, namely $\zeta_b^{l+js}$ for $0\le j<d$. If a prime $q\mid d$ does not divide $s$, there exists $j$ in this range for which $q\mid l+js$ (choose one residue class modulo $q$, which occurs because $q\mid d$). Then that eigenvalue is not primitive of order $b$, and a nontrivial power of $B$ fixes its eigenline, contradicting freeness. Thus the necessary arithmetic condition is
\begin{equation}\label{arith}
 \text{each prime factor of }d\text{ divides }s.
\end{equation}

Because $d>1$, condition \eqref{arith} implies $s>1$. Conversely, assume \eqref{arith}. For $A^xB^y$ choose $0\le x<m$, $0\le y<b$ and put $g_0=(y,d)$ and $L_0=d/g_0$ (with $g_0=d,L_0=1$ when $y=0$). In a block \eqref{blocks} its underlying permutation sends basis index $i$ to $i-y$ modulo $d$. Every orbit $\mathcal O$ has length $L_0$. The characteristic polynomial on that cyclic orbit is
\begin{equation}\label{orbit}
 X^{L_0}-\zeta_m^{kx\sum_{i\in\mathcal O}r^i}\zeta_s^{l y/g_0}.
\end{equation}
Indeed, the matrix on this orbit is a weighted cyclic permutation, so its characteristic polynomial is $X^{L_0}$ minus the product of its weights. Each diagonal $A^x$ factor contributes one eigenvalue indexed by an element of the orbit, so their product is the first root in \eqref{orbit}. Across $L_0$ successive applications of $B^y$ there are $L_0y/d=y/g_0$ complete wraps around the cyclic $d$-basis, each contributing the phase $\zeta_s^l$; this gives the second root. These arguments also apply when the orbit has length one. If $L_0>1$, choose any prime $q\mid L_0$. It divides $d$ and hence $s$ by \eqref{arith}, and $(L_0,y/g_0)=1$ by construction. Since also $l\in U_s$, the second root in \eqref{orbit} is not one (its exponent is not divisible by $q$). The first root has order dividing $m$, coprime to $s$, so their product cannot be one. The polynomial cannot have root one on any orbit. If $L_0=1$, then $d\mid y$ and the matrix is diagonal with eigenvalues $\zeta_m^{kx r^i}\zeta_s^{l y/d}$. Because $m,s$ are coprime and $k,r$ and $l$ are units in their moduli, such an eigenvalue is one if and only if $m\mid x$ and $s\mid y/d$, that is, only for the identity group element. This proves freeness of every block. Direct sums of these blocks are free as each summand has no fixed vector for any nonidentity element. Thus \eqref{arith} is necessary and sufficient for any free representation and, when one exists, all its irreducible summands have dimension $d$.

\end{proof}

\section{Conjugacy types for fixed abstract group}\label{sec:conj}
\begin{lemma}\label{lem:automorphism}
For the presentation \eqref{semigroup} with $(m,r-1)=1$, every automorphism acts on $(A,Z)$ by $(A^a,Z^c)$ for $a\in U_m$ and $c\in U_s$ satisfying $c\equiv1\pmod{(d,s)}$, and every such pair is realized.
\end{lemma}
\begin{proof}
Since $A$ generates the characteristic commutator subgroup $G'$, any automorphism sends
\[
 A\mapsto A^a,\quad
 B\mapsto A^vB^w,\qquad a\in U_m,\ w\in U_b.
\]
Preservation of the relation forces $r^w\equiv r\pmod m$, hence $w\equiv1\pmod d$. For such $w$, the sum of $d$ successive powers $1+r^w+\cdots+r^{(d-1)w}$ is zero modulo $m$: multiply it by the unit $r-1$ and use $r^w\equiv r\pmod m$ and $r^d\equiv1\pmod m$. Therefore $(A^vB^w)^d=B^{dw}$ and the automorphism sends $Z$ to $Z^w$. Conversely, taking $v=0$ and any $a\in U_m,w\in U_b$ with $w\equiv1\pmod d$ gives an automorphism: the defining relations hold, and the two images generate because $a,w$ are units. The possible residues $c=w\bmod s$ are exactly
\begin{equation}\label{mult}
 c\in U_s,\qquad c\equiv1\pmod h,\qquad h=(d,s).
\end{equation}
Necessity follows from $w\equiv1\pmod d$ and $c\equiv w\pmod s$. Sufficiency follows from the generalized Chinese remainder theorem for $w\equiv1\pmod d$ and $w\equiv c\pmod s$; consistency is precisely the stated congruence. Any solution is coprime to $ds=b$, since every prime of $b$ divides $d$ or $s$ and the corresponding residue is a unit. Thus all these $c$ are realized.
\end{proof}

Let $S,T$ be the multisets of labels $(k\langle r\rangle,l)$ of two nonempty sums of free blocks of equal dimension. Write $(a,c)T$ for multiplying the two label coordinates by $a$ and $c$. Let $-T$ denote the multiset obtained by simultaneous negation of both labels (conjugation of each block).
\begin{proposition}\label{prop:matching}
Each of the following equivalence relations on the image groups holds if and only if the corresponding condition is satisfied.
\smallskip

\noindent\emph{Unitary conjugacy:}
\begin{equation}\label{unitary}
 S=(a,c)T\quad\text{for some }a\in U_m,\ c\text{ satisfying }\eqref{mult}.
\end{equation}
\noindent\emph{Real orthogonal conjugacy:}
\begin{equation}\label{real}
 S\sqcup(-S)=(a,c)(T\sqcup(-T))
 \quad\text{for }a,c\text{ as in }\eqref{unitary}.
\end{equation}
\noindent\emph{Elementwise equality of unitary eigenvalue multisets under a bijection:}
\begin{equation}\label{weak}
 S=(a,c)T\quad\text{for some }a\in U_m,\ c\in U_s,
\end{equation}
Here the last condition imposes no congruence modulo $h$.
\end{proposition}
\begin{proof}
\emph{Unitary conjugacy.} To see necessity, conjugacy of the images gives an automorphism of the abstract group because both representations are faithful, and an equivalence of the representations after precomposing one with this automorphism. The transformation of labels under this precomposition is determined by its action on $A$ and $Z$: their spectra (including the joint eigenvalues) become those with $k$ multiplied by $a$ and $l$ by $c$. The block classification, or decomposing their simultaneous $(A,Z)$ eigenspaces into $r$-orbits, shows equality of the multisets. Conversely, for parameters satisfying \eqref{mult}, the constructed automorphism with $v=0$ changes the labels exactly in this way, so the given multiset equality yields equivalence of the direct sum representations and hence unitary conjugacy of images.

\emph{Real orthogonal conjugacy.} Necessity follows by first complexifying a real orthogonal equivalence: the complexification of the underlying real representation of a complex unitary representation is its sum with its complex-conjugate representation, as is seen by decomposing into the $+i$ and $-i$ eigenspaces of the complexified complex-structure operator. The same induced automorphism acts on the abstract group, so applying the block test gives \eqref{real}. Conversely, the multiset equality allows individual blocks to be paired modulo simultaneous negation, after the common automorphism. Blocks with unchanged label are matched by unitary equivalence; for opposite labels use complex conjugation followed by such an equivalence. Both are real isometries, and their orthogonal direct sum gives the required real conjugacy.

\emph{Elementwise eigenvalue matching.} Choose a unit $w$ modulo $b$ lifting $c$ (any unit modulo $s$ lifts, by avoiding primes of $b$ not in $s$ via the Chinese remainder theorem). Compare an element $A^xB^y$ in the representation with labels $S$ to $A^{ax}B^{wy}$ in that with labels $T$. This is a bijection on the abstract group because its coordinate parameters are multiplied by units. The shift permutations on the $d$ basis indices by $y$ and $wy$ have the same orbit sets: $w$ is coprime to $d$, so they generate the same cyclic subgroup of $\Z/d$. In formula \eqref{orbit} the orbit length and sum $\sum_{i\in\mathcal O}r^i$ are the same on both sides, and multiplication of $x$ by $a$ and $y$ by $w$ produces exactly the same root factors as multiplying $k$ and $l$ by $a$ and $c$ respectively. Thus their characteristic polynomials agree on all orbits, and then for all blocks with multiplicities. Conversely, suppose a bijection preserves the eigenvalue multisets, and let $g=A^xB^y$ match the element $AZ$ of order $ms$. Let $t=\operatorname{ord}(B^y)$, the order of the image of $g$ in $G/\langle A\rangle$. Then $t\mid b$ and $g^t\in\langle A\rangle$, so $ms=\operatorname{ord}(g)\mid tm$, giving $s\mid t$. On the other hand, $t\mid ms$ and $(t,m)=1$, so $t\mid s$. Thus $t=s$, and the unique subgroup of order $s$ of $\langle B\rangle$ is $\langle Z\rangle$. We have $B^y=Z^c$ with $c\in U_s$. Since $A$ and $Z$ commute and $(m,s)=1$, the order of $A^xZ^c$ equals $\operatorname{ord}(A^x)s$; hence $x\in U_m$. Writing $a=x$, the primitive eigenvalues of $AZ$ on a block are $\zeta_m^{kr^i}\zeta_s^l$. Because $m,s$ are coprime these eigenvalues uniquely specify each pair of exponents modulo $m,s$ by their two root components; collecting the $r$-orbits gives precisely the label multiset. Equality with the spectra of $A^aZ^c$ therefore gives \eqref{weak}. The elementwise criterion uses a bijection of the underlying sets, whereas Lemma~\ref{lem:automorphism} describes the automorphisms relevant to conjugacy.

\end{proof}

\section{The odd-dimensional center obstruction}\label{sec:center}
Suppose again that $G$ is noncyclic and admits a free unitary representation in odd complex dimension $n$. By Propositions~\ref{prop:typeI} and~\ref{prop:blocks}, it has the presentation \eqref{semigroup}; every free summand has complex dimension $d>1$, so $d\mid n$ and $d$ is odd. Choose any prime $q\mid d$, necessarily odd. By \eqref{arith} it also divides $s$. Consider the group element
\[
 z_0=B^{b/q}=Z^{s/q}.
\]
It is central and has order $q$. Every automorphism fixes it: by Lemma~\ref{lem:automorphism} such an automorphism sends $Z$ to $Z^w$, with $w\equiv1\pmod d$, and since $q\mid d$ we have $w\equiv1\pmod q$, so $z_0$ is sent to $z_0^w=z_0$. This conclusion holds for the whole subgroup generated by $z_0$, pointwise. Because the action is free, all the eigenvalues of its matrix $\rho(z_0)$ are primitive $q$-th roots, or else a nonidentity power fixes a vector. For odd prime $q$ none of those roots is real. If the image group were conjugate in $U(n)$ to its complex-conjugate image, the induced automorphism would have to fix this group element. It would therefore give unitary conjugacy of $\rho(z_0)$ with $\overline{\rho(z_0)}$. Their eigenvalue multisets could agree only by pairing each nonreal root with its distinct complex-conjugate root with equal multiplicities; this would force the total dimension even. This contradicts odd $n$. Theorem~\ref{odd} now follows from the spectral and Riemannian equivalence of conjugate groups proved in Lemma~\ref{lem:conjugate}.

\section{Prime-dimensional class counts and minimum order}\label{sec:prime}
Suppose $n$ is an odd prime. Because $d>1$ divides $n$, necessarily $d=n$, and a free representation of dimension $n$ consists of exactly one irreducible block. The condition \eqref{arith} yields $n\mid s$, hence $h=(d,s)=n$. By \eqref{unitary}, the first unit label $k\langle r\rangle$ can always be changed to any other by choosing the multiplier $a$, independently of the second coordinate. The second label $l\in U_s$ can be multiplied by any unit $c$ satisfying $c\equiv1\pmod n$. Thus the unitary conjugacy classes are in bijection with the residues $l\bmod n$ in $U_n$. To justify completeness, equality modulo $n$ of two unit labels makes their ratio a unit modulo $s$ congruent to one modulo $n$, so it is an allowable multiplier. Every nonzero residue modulo $n$ is attained by a unit modulo $s$: for each other prime factor of $s$ choose residue one to avoid it and use the Chinese remainder theorem together with any chosen lift of the nonzero residue at the $n$-power part. This gives exactly $n-1$ classes.

Equation \eqref{weak} holds for every pair of single-block labels (choose arbitrary unit multipliers in each coordinate). Therefore all classes admit the required elementwise unitary eigenvalue correspondence, and the corresponding invariant dimensions agree in every finite-dimensional unitary representation by the character averaging argument of Lemma~\ref{lem:conjugate}. For real orthogonal conjugacy, Equation \eqref{real} for a single block is equality of the two-label multisets comprising a label and its negative, up to the common multipliers. In particular, its second coordinate residue is determined modulo $n$ up to sign, since $c\equiv1\pmod n$. Conversely, if those residues are equal up to sign, after possibly conjugating one of the blocks their residues agree and a unitary conjugacy exists by the first part of the proof. Real orthogonal conjugacy thus identifies precisely the pair of residues $l$ and $-l$ in $U_n$, distinct because $n$ is an odd prime. This gives $(n-1)/2$ real orthogonal conjugacy classes and proves Theorem~\ref{prime}.

In dimension $n=3$ there are consequently exactly two unitary conjugacy classes and one real orthogonal class for each eligible fixed noncyclic group. These classes are complex conjugates, as negation pairs the only two nonzero residues modulo three. Their quotient CR structures are different by \cite[Theorem 2.2]{GLR}, and the inherited Riemannian metrics are isometric. Their harmonic dimensions all agree. It remains to minimize $|G|$ among groups that can occur. With $d=3$, condition \eqref{arith} forces $3\mid s$, hence $9\mid b$. Also $m>1$ and $(m,3)=1$ by the coprimality hypothesis. For every prime $\ell\mid m$, the reduction of $r$ in $U_\ell$ satisfies $r^3\equiv1\pmod\ell$, so its order divides three. That order cannot be one because $(m,r-1)=1$, so it equals three. Hence, $3\mid(\ell-1)$ by the size of the unit group modulo a prime. The smallest prime with this property is $7$. Thus $m\ge7$, $b\ge9$, and $|G|=mb\ge63$. The explicit pair of Proposition~\ref{prop:explicit} uses $m=7,b=9,r=2$ and attains equality. This proves the minimality and the complete five-dimensional fixed-group statement of Theorem~\ref{five}.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}